\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,graphicx,xcolor}
\definecolor{ink}{HTML}{172D48}
\definecolor{sea}{HTML}{00756B}
\definecolor{rust}{HTML}{BE4425}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea]{hyperref}
\hypersetup{pdftitle={Two smaller seeds for the expanding spiral of Langton's ant}}
\newcommand{\head}[1]{{\small\sffamily\color{sea}LANGTON'S ANT\hfill #1}\par\vspace{-4pt}{\color{sea}\hrule}\vspace{12pt}}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries\color{ink}#1}\par}
\newcommand{\pairfig}[4]{\begin{center}\begin{minipage}[t]{.44\linewidth}\centering\includegraphics[width=\linewidth]{#1.png}\par{\small\sffamily #2}\end{minipage}\hfill\begin{minipage}[t]{.44\linewidth}\centering\includegraphics[width=\linewidth]{#3.png}\par{\small\sffamily #4}\end{minipage}\end{center}}

\newcommand{\byline}{\textit{RYO MORIHARA}\par}
\hypersetup{pdfauthor={RYO MORIHARA}}
\begin{document}
\head{RESEARCH NOTE\quad / \quad 20 DEC 2026}
{\LARGE\bfseries\color{ink} Two smaller seeds for the expanding\\spiral of Langton's ant\par}
Contributed by \byline
{\small\textbf{AI use statement.} The configurations, formal proofs and manuscript were generated by OpenAI Codex under the direction of the contributor.\par}
\textbf{Abstract.} Gundersen constructed a finite board with 741 black squares on which Langton's ant follows an expanding square spiral. We give two initial configurations for the same spiral. One uses 385 black squares. The other uses 487 and fits in a $46\times46$ square. A finite test on the sites where two boards differ certifies agreement of the entire future turn sequences after explicit delays. We formalize both results in Lean 4. Neither bound is claimed to be optimal.

\sect{1\quad Two bounds}
On $\mathbb Z^2$, the ant turns right on white and left on black, flips the current colour and advances one unit. East increases $x$ and north increases $y$. The board outside each displayed rectangle is white. The starting position need not be central.

\pairfig{seed385}{\textbf{A}\quad 385 black squares in $42\times52$}{seed487}{\textbf{B}\quad 487 black squares in $42\times46$}
{\small The ring marks the starting square. Both panels use the same scale. Exact data are on page 3.}

\textbf{Theorem.} Neither board has an eventually periodic turn sequence. In particular, neither ant ever settles into the standard 104-turn highway.

\textbf{Construction.} We searched backwards from the reference trajectory [1]. Fixing every colour and the pose determines a unique predecessor. We instead left unconstrained sites whose colours could not affect the required future. At such a site the search could try either colour. We sampled alternative backward paths and retained improvements in black count or bounding dimensions. The resulting boards can be verified independently of this randomized search.
\newpage
\head{PROOF\quad / \quad 02}
\sect{2\quad From finite disagreement to permanent agreement}
Use the coordinates of the reference board [1, 2]. Write $R$ for its set of black squares and $V_k$ for the sites read during lap $k$, numbering from zero. The reference ant starts at $(-8,40)$ facing north. The first lap takes 2,488 steps and reads 1,277 distinct sites.

Define $f(x,y)=(g(x),g(y))$, where $g(u)=u+2$ for $u<0$ and $g(u)=u-2$ otherwise. By Gundersen's Lemma 2 and the realization of the proposed laps in [1], each site read in lap $k+1$ has its partner in lap $k$:
\[
 z\in V_{k+1}\quad\Longrightarrow\quad f(z)\in V_k.
\]
This comparison is between visits. It does not require the two boards to be identical.

\textbf{Finite test.} Run a candidate until its pose agrees with the reference start. Let $B$ be its black set then and let $D=B\mathbin{\triangle}R$ be the sites with unequal colours. Starting with $D$, repeatedly add the partners of all current sites until no new site appears. Denote the resulting set by $S$. The procedure terminates since each coordinate eventually cycles in $\{-2,-1,0,1\}$.

\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{lrrrrr}
\hline
Seed & Delay & $|B|$ & $|D|$ & $|S|$ & $|S\cap V_0|$\\
\hline
A & 17,542 & 1,657 & 916 & 1,417 & 0\\
B & 18,487 & 1,820 & 1,079 & 1,502 & 0\\
\hline
\end{tabular}
\end{center}

\textbf{Proof.} The finite computations above give $D\subseteq S$, $f(S)\subseteq S$ and $S\cap V_0=\varnothing$. If the reference ant read any $z\in S$ on lap $k$, then $f^k(z)$ would be both in $S$ and in $V_0$, a contradiction.

At the indicated delay the poses match and colours agree outside $S$. Each next step reads a common colour outside $S$, makes the same turn and flips the same site. Induction on steps therefore gives identical subsequent poses and turns. An eventual period for either candidate would also be an eventual period for the reference turns, contradicting Theorem 1 of [1]. $\square$

\sect{3\quad What the formal proof checks}
For each seed, Lean checks the black count, coordinate bounds, finite replay, agreement outside a closed set and avoidance on the first lap. It then proves synchronization and nonperiodicity using the reference development [2]. A rigid change of coordinates normalizes the initial pose. The table gives independently computed counts. The proof requires the set inclusions and disjointness, not minimality of the closed set.
\newpage
\head{REPRODUCTION\quad / \quad 03}
\sect{4\quad Exact initial configurations}
Read the hexadecimal words left to right, then top to bottom. Each word is one row. Expand to 44 bits, drop the two leading zero bits, and read the remaining 42 bits from west to east. A one means black. Decrease $y$ by one after each row.

\textbf{A}\quad Upper left $(-20,30)$. Start at $(7,-15)$ facing north.
{\small
\begin{verbatim}
0000c000000 00192000000 00249300000 00112980000
00e043400c0 01118560060 03904ad02d0 00d31858690
00003b36aa0 00d4452a080 00200d2b8c4 00401010201
0120028c207 01600560200 00800000000 008000001c0
01600000318 01600000108 00800000010 00800000010
01600000000 01600000000 00880000010 00700000028
06300000088 09980000250 11020000420 123a0000040
113c0000200 00020000aa0 0f3900006d0 10180002750
0e540001120 141000008c8 22880001218 29080001210
15500001440 00200001200 08000200580 10000c00580
142814804c0 09512703ac0 01448024080 0546f080580
096d9803b80 0b00a9211d0 06004780b60 03000160c20
000003804f0 00000609260 00000024000 00000300000
\end{verbatim}
}
\textbf{B}\quad Upper left $(-19,28)$. Start at $(13,-16)$ facing west.
{\small
\begin{verbatim}
00906600000 00b49f00000 001a4680180 00b08ac00c0
0c099ea05a0 08223030d20 01d87429540 00b0885f500
00a0003d588 004009b8c08 0008cd78004 00208e3c002
00401bb8001 00400490007 00800420002 00e0000001c
00700100000 00700280000 01700040008 01b00180014
00e00940004 00401076048 0c80246e020 13e07110134
221bb92008a 24736a804c2 22401780224 00040441334
1e72000088e 2030048cb7e 1ca8f1138c4 1400b0522b8
0b100019090 012000409e0 0300013c040 00840480180
0c8c08a7500 2647f0da300 359e2102380 1c642638480
04a56449400 0c886988000 0aaec1d9280 01d8f932480
00003480400 00006000000
\end{verbatim}
}
\textbf{Verification.} In the \href{https://github.com/chw5gvkd82-cpu/langtons-ant-spiral-seeds/releases/tag/v1.0.0}{GitHub archive (v1.0.0)} run \texttt{python ancestors/recheck.py}. Add \texttt{--lean} with Lean 4.19.0, Git and Lake available. The theorems named \texttt{nonperiodic} are in namespaces \texttt{Spiral385x17542} and \texttt{Spiral487x18487}.

\textbf{AI disclosure.} The human participant selected the problem, requested smaller configurations and formal verification, and discussed the reasoning. OpenAI Codex designed and ran the search, generated the configurations, wrote the proof and verification code, and drafted the manuscript and figures. No independent human review is claimed.

{\small Copyright 2026 RYO MORIHARA. Text and figures under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. New code under MIT.}\par
\textbf{References}\par
{\small [1] B. Gundersen. \emph{Langton's ant need not build a highway}. Hexagon, 19 December 2026. \href{https://hexagonmath.org/2612.04270v1}{2612.04270v1}.\par
[2] B. Gundersen. \href{https://github.com/404RubberDuck/langton-ant/tree/v1.0.1}{\texttt{404RubberDuck/langton-ant}}, v1.0.1. Reference configuration and Lean proofs.}
\end{document}